\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={A coefficientwise bound for fixed-column hook enumerators},
pdfauthor={Daniel Cahill; AI-assisted mathematical derivation and formalization}]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\ord}{\preceq}
\title{\color{ink}\bfseries A coefficientwise bound for fixed-column hook enumerators}
\author{Daniel Cahill\\ \small Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Conjecture 1 of Philip Cuthbertson
(\emph{Integers} 25 (2025), A28), concerning positivity of a
difference of generating functions for partition statistics.
In fact the hook generating function is dominated coefficientwise
by the generating function for partitions containing at least
one part of size $m-1$, rather than the larger series counting
such parts with multiplicity. We give an explicit injection and
an algebraic proof by a finite Gaussian-polynomial telescoping
identity. The original unrestricted inequality is formally
verified in Lean 4 for every coefficient, using stabilized
formal power series and no bounded-case assumption.
\end{abstract}

\section{Statement}
For $r\ge 0$, use $(z;q)_r=\prod_{i=0}^{r-1}(1-zq^i)$,
and interpret infinite products and reciprocals coefficientwise
as formal power series over $\mathbb Z$. Write
$F\ord G$ if every coefficient of $G-F$ is nonnegative, and
$P(q)=1/(q;q)_\infty$.
Cuthbertson \cite[Theorem 4]{Cuthbertson} derived
\begin{equation}\label{H}
H_{m,k}(q)=
\frac{q^{m+k-1}}{(q^k;q)_\infty}
\sum_{l=1}^k
\frac{q^{(m-1)(k-l)}(q^m;q)_{l-1}}
{(q;q)_{l-1}(q;q)_{k-l}}
\end{equation}
as the generating function enumerating hooks of size $k$ in
column $m$ of all partitions. His Conjecture 1
(p. 13) states that for $k\ge m\ge2$,
\begin{equation}\label{literal}
\frac{q^{m-1}}{(1-q^{m-1})(q;q)_\infty}-H_{m,k}(q)
\end{equation}
is positive. The displayed series, rather than a shifted
variant suggested by the following prose, is the precise
object proved here.

\begin{theorem}\label{main}
For every $m\ge 2$ and $k\ge1$,
\[
H_{m,k}(q)\ord q^{m-1} P(q)
\ord \frac{q^{m-1}P(q)}{1-q^{m-1}}.
\]
In particular the literal Conjecture 1 holds over its entire
original domain. For $k\ge m\ge2$, every coefficient of
\eqref{literal} of degree at least $m-1$ is strictly positive.
\end{theorem}

\section{A weight-preserving injection}
Let $a=m-1$ and put $j=k-l$, so $0\le j\le k-1$.
Define the ordinary Gaussian polynomial
\[
G(a,c)=\frac{(q^{a+1};q)_c}{(q;q)_c}.
\]
In the standard partition interpretation \cite{Andrews}, this enumerates partitions fitting an $a$-by-$c$ rectangle:
at most $a$ parts, each at most $c$.
For completeness, both the rectangle generating polynomial
and the displayed product satisfy
\[
G(a,c)=G(a,c-1)+q^cG(a-1,c)
\]
for $a,c\ge1$, with $G(0,c)=G(a,0)=1$. On the combinatorial
side separate objects containing a part of size $c$ and
delete one such part. On the algebraic side, after clearing
the common denominator, use
$1-q^{a+c}=(1-q^c)+q^c(1-q^a)$.
This establishes the identity and coefficient nonnegativity.

Each coefficient of \eqref{H} counts tuples
$(j,R,S,B)$, with $R$ fitting the $a$-by-$(k-j-1)$
rectangle, $S$ a partition with parts at most $j$,
and $B$ a partition with parts at least $k$.
Its weight is
\[
n=a+k+aj+|R|+|S|+|B|.
\]
Pad $R$ with zeros to $a$ entries, listed in decreasing order.

If $j\ge1$, define $\mu$ to consist of the parts of $B$,
the $a$ entries $R_i+j$, one additional part $j$,
the parts of $S$, and $k-j$ additional ones.
Every shifted entry is between $j$ and $k-1$.
The resulting partition has weight
\[
|B|+|R|+aj+j+|S|+(k-j)=n-a.
\]
It determines the tuple: the parts at least $k$ are $B$.
The $(a+1)$st largest of the remaining parts equals $j$,
since the $a$ shifted entries are at least $j$ and every
other small part is at most $j$. Subtract $j$ from the
largest $a$ small parts to recover $R$; delete one more
part $j$ and $k-j$ ones, leaving $S$.
Equal part sizes cause no ambiguity, as all operations act
on multisets.

If $j=0$, then $S$ is empty. Instead, form $\mu$ from
$B$, one extra part $k$, and the positive entries of $R$.
Again its weight is $n-a$. This case is distinguished by
having at most $a$ parts below $k$; the preceding case has
at least $a+1$. Recover $R$ from those small parts and
delete one $k$ among the large parts to recover $B$.

Thus every tuple is recovered from $\mu$ and the map is
injective, proving
$[q^n]H_{m,k}\le p(n-a)$
(with $p(t)=0$ for negative $t$). Adding one part $a$
to a partition of $n-a$ is a bijection onto the partitions
of $n$ containing that part.
This proves the stronger first inequality.
The second follows because the multiplicity enumerator
is $q^aP(q)/(1-q^a)$, which counts a partition with
$j$ copies of part $a$ exactly $j$ times.

\section{An algebraic proof suitable for formal verification}
Set $P_j=1/(q;q)_j$ and fix arbitrary $a,b\ge0$.
We first establish the finite identity
\begin{equation}\label{T}
T_a=\sum_{j=0}^b q^{(a+1)j}P_jG(a,b-j)=P_b.
\end{equation}
For $a=0$, the identity follows from $G(0,c)=1$ and
$q^jP_j=P_j-P_{j-1}$ for $j\ge1$.
The Gaussian quotient also satisfies, for $c\ge1$,
\begin{equation}\label{Gdiff}
G(a+1,c)-G(a,c)=q^{a+1}G(a+1,c-1).
\end{equation}
Indeed, factor the shared numerator and cancel
$(1-q^c)P_c=P_{c-1}$. The case $c=0$ has difference zero.
In $T_{a+1}-T_a$, the bracket
$q^jG(a+1,b-j)-G(a,b-j)$ splits into
\[
(q^j-1)G(a+1,b-j)+G(a+1,b-j)-G(a,b-j).
\]
After multiplication by $q^{(a+1)j}P_j$,
the first group, for $1\le j\le b$, is
$-q^{(a+1)j}P_{j-1}G(a+1,b-j)$.
By \eqref{Gdiff}, the second group, for $0\le j<b$, is
$q^{(a+1)(j+1)}P_jG(a+1,b-j-1)$.
They cancel by reindexing. Induction proves \eqref{T}.

Now put $b=k-1$ and
$L=(q^k;q)_\infty^{-1}$. Since $P=P_b L$, the difference
between the stronger comparison series and \eqref{H},
after extracting $q^a$, is
\begin{align}
P-q^{-a}H_{m,k}
&=L\sum_{j=0}^{k-1}
q^{(a+1)j}(1-q^{k-j})P_jG(a,k-1-j).\label{decomp}
\end{align}
Here the notation $q^{-a}H$ means the unique formal power
series obtained by factoring out the monomial $q^a$.
Identity \eqref{decomp} follows from \eqref{T} and
$k+aj=(a+1)j+(k-j)$.

In the $j=0$ summand, $(1-q^k)$ cancels the first
geometric inverse in $L$, leaving a product of series
with nonnegative coefficients. For $1\le j<k$,
\[
(1-q^{k-j})P_j
=\left(\sum_{i=0}^{k-j-1}q^i\right)
\prod_{i=2}^{j}(1-q^i)^{-1},
\]
again coefficientwise nonnegative. Every other factor in
\eqref{decomp}, including the Gaussian polynomial, is
nonnegative. This proves the first inequality algebraically.

To justify every coefficient of the displayed infinite products,
replace $L$ by $\prod_{i=k}^{k+t}(1-q^i)^{-1}$ and $P$
by $P_{k+t}$ for any $t\ge0$. The algebraic proof is
unchanged. For degree $n$, choose $t\ge n$; omitted factors
have constant term $1$ and their first nonconstant term
has degree greater than $n$. Thus the finite proof yields
the exact same coefficient in the infinite series for every
$n$, with no finite bound on the theorem.

For strictness in \eqref{literal}, when $a\le n<2a$,
$H_{m,k}$ has no term of degree $n$ because $a+k>2a$,
and $[q^n]q^aP/(1-q^a)\ge p(n-a)\ge1$.
When $n\ge2a$, use the stronger proved bound and
\[
\frac{q^aP}{1-q^a}-q^aP=\frac{q^{2a}P}{1-q^a}.
\]
Its degree-$n$ coefficient is at least $p(n-2a)\ge1$,
completing strictness.

\section{Formal verification and reproduction}
The accompanying Lean 4 project uses integer-coefficient
formal power series. The inverse of $(1-q^d)$ for positive
$d$ is defined by the exact divisibility indicator on the
coefficient index, and its inverse identity is verified.
Gaussian polynomials are defined by the literal product
numerator and geometric inverse denominator, and their
positivity follows from the same recurrence used above.
The finite positivity proof works for arbitrary cutoff.
The infinite products are defined by their stabilized
coefficients; the source proves stabilization and agreement
for every degree. No external enumeration is a proof premise.

\begin{center}
\small
\begin{tabular}{ll}
\toprule
Obligation & Lean declaration\\
\midrule
Geometric inverse, Gaussian positivity & \texttt{geom\_cancel}, \texttt{G\_pos}\\
Finite telescoping identity & \texttt{T\_eq}\\
Finite strong and original bounds & \texttt{strong\_cut}, \texttt{full\_cut}\\
Infinite-product stabilization & \texttt{TailInf\_agree}, \texttt{PInf\_agree}\\
Literal original formula & \texttt{S\_literal\_eq}, \texttt{original\_C1}\\
Expanded original and stronger bounds & \texttt{literal\_original}, \texttt{literal\_stronger}\\
Strict support & \texttt{strict\_original\_support}\\
\bottomrule
\end{tabular}
\end{center}
The clean source-only replay is pinned to Lean 4.19.0,
Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/tree/c44e0c8ee63ca166450922a373c7409c5d26b00b}{\texttt{c44e0c8}},
kernel trust level zero. The final axiom audits list only
\texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. The formal proof addresses the exact
displayed series and every coefficient. The combinatorial
interpretation of \eqref{H} is attributed to the original
source; the explicit injection above is an independent
ordinary mathematical proof, not a separately claimed
Lean formalization of hook statistics.

An independent exact integer diagnostic checks the tuple
bijection of the injection and literal hook counts on
1000 cases ($1\le k\le8$, $2\le m\le6$, $0\le n\le24$),
including 69,575 tuples. This is supplementary evidence
only, not a premise of any theorem.

\paragraph{Disclosure.}
The derivations, formalization, and manuscript were developed
with AI assistance under the research direction of Daniel Cahill.
The source proofs and reproduction details are provided for
independent evaluation. No journal peer-review acceptance or
guaranteed priority is claimed.

\end{document}